\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\xp}{x_p}
\title{Exact microscopic ambiguity of a rigid multi-reservoir spin-down model with unknown initial lags}
\author{Lin Tao\\Independent Researcher, Shanghai, China}
\date{}
\begin{document}
\maketitle
\begin{abstract}
In a constant-coupling multi-reservoir rotation model, we ask whether a complete exact normal-component trajectory determines the individual relaxation rates and inertia fractions when the initial superfluid lags are unknown. With known normal fraction, nonzero constant torque, absolute initial total angular momentum and full visibility of all decay modes, we prove exact identification for at most two reservoirs and a local exact $(N-2)$-dimensional ambiguity for $N\ge3$. The two rate invariants are the product and reciprocal sum. A rank-one secular formula reconstructs positive inertia fractions and actual initial lags for every nearby admissible rate list in the fiber. An explicit three-reservoir example has positive lags throughout the mathematical trajectory. A prescribed normal-only impulse is a different calibration and removes this ambiguity.
\end{abstract}
\section{Model and observation}
Multi-component rigid rotation with mutual friction is commonly used to model pulsar glitch transients; see, for example, the generic initial-lag three-component analysis of Montoli et al.~\cite{montoli} and the glitch-rise analysis of Graber et al.~\cite{pizzo}. We study one stipulated constant-coupling inverse problem, not the inference of reservoir counts from actual glitch data.
Normalize total inertia to one. Fix the number $N\ge1$ of reservoirs and the known normal fraction $0<\xp<1$. Unknown fractions $x_a>0$ sum to $1-\xp$; unknown rates obey $0<\gamma_1<\cdots<\gamma_N$. The equations with known constant normalized torque $D<0$ are
\begin{equation}\label{ode}
 \xp\dot\Omega_p=D+\sum_{a=1}^N x_a\gamma_a(\Omega_a-\Omega_p),
 \qquad \dot\Omega_a=-\gamma_a(\Omega_a-\Omega_p).
\end{equation}
The initial total angular momentum $L_0$ is known, as is the full exact $\Omega_p(t)$ for $t\ge0$, including its absolute drift intercept. Initial lags $\omega_a(0)=\Omega_a(0)-\Omega_p(0)$ are unknown and strictly positive. We assume every distinct decay mode contributes nonzero amplitude to the observed curve. The rates are effective coefficients; they do not separately resolve microscopic friction and other factors. Infinite-time spin-down is a mathematical extrapolation of \eqref{ode}, not a prediction of indefinite stellar rotation.
\begin{theorem}\label{main}
On this class, the full record determines all rates, inertia fractions and initial lags if $N\le2$. For $N\ge3$, every admissible fully visible state has a local smooth $(N-2)$-dimensional fiber with identical full record, known $\xp,D,L_0$ and positive initial lags. The fiber is locally parametrized by the ordered strictly interlacing rates subject to the two constraints
\[
 \prod_a\gamma_a=\xp\prod_i\lambda_i,\qquad
 \sum_a\gamma_a^{-1}=C+\sum_i\lambda_i^{-1},
\]
where $\lambda_i$ are the measured decay exponents and $C=\sum_a x_a/\gamma_a$ is recovered from the drift intercept.
\end{theorem}
\section{Lag dynamics and secular rational function}
Put $x=(x_a)$, $\Gamma=\operatorname{diag}(\gamma_a)$ and $\mathbf 1=(1,\ldots,1)^T$. Summation of \eqref{ode} gives $L(t)=L_0+Dt=\Omega_p+x^T\omega$. Subtracting the normal equation from the reservoir equations gives
\begin{equation}
 \dot\omega=-M\omega-D\mathbf1/\xp,\quad
 M=\Gamma+\mathbf1 x^T\Gamma/\xp.
\end{equation}
The steady lag is $\omega^*_a=-D/\gamma_a$; set $v=\omega-\omega^*$. Therefore
\begin{equation}\label{record}
 \Omega_p(t)=L_0+Dt+DC-x^Te^{-Mt}v(0).
\end{equation}
Conversely, any solution of this lag equation and the total momentum identity reconstructs \eqref{ode}: differentiating $\Omega_p=L-x^T\omega$ gives $\xp\dot\Omega_p=D+x^T\Gamma\omega$ using $x^T\mathbf1=1-\xp$, and $\dot\Omega_a=\dot\Omega_p+\dot\omega_a=-\gamma_a\omega_a$.

Conjugation by $\operatorname{diag}(\sqrt{x_a\gamma_a})$ makes $M$ the real symmetric positive rank-one update $\Gamma+uu^T/\xp$, with $u_a=\sqrt{x_a\gamma_a}$. The determinant lemma gives
\begin{equation}\label{secular}
 F(s)=\frac{\det(sI+M)}{\det(sI+\Gamma)}
 =1+\frac1{\xp}\sum_a\frac{x_a\gamma_a}{s+\gamma_a}
 =\frac{\prod_i(s+\lambda_i)}{\prod_a(s+\gamma_a)} .
\end{equation}
At a pole no numerator zero occurs, by nonzero residue. Between consecutive rates the function $\sum_a x_a\gamma_a/(\lambda-\gamma_a)$ strictly decreases from $+\infty$ to $-\infty$, and above the largest rate it decreases from $+\infty$ to zero. The equation with right side $\xp$ therefore gives the $N$ simple eigenvalues
\[
 0<\gamma_1<\lambda_1<\gamma_2<\lambda_2<\cdots<\gamma_N<\lambda_N .
\]
For each $i$, define $(e_i)_a=(\lambda_i-\gamma_a)^{-1}$. The same secular equation yields $M e_i=\lambda_i e_i$ and
\begin{equation}\label{visible}
 \lambda_i x^T e_i=\xp+\sum_a x_a=1 .
\end{equation}
Thus the readout is nonzero on every eigenvector, though a particular initial state could have zero modal amplitude. By the visibility assumption we can write
\begin{equation}\label{visiblecurve}
 \Omega_p(t)=L_0+Dt+DC-\sum_i A_i e^{-\lambda_i t},\qquad A_i\ne0 .
\end{equation}
The absolute intercept determines $C$ because $D\ne0$. Uniqueness of the remaining ordered exponents and amplitudes follows by subtracting two finite exponential sums, multiplying by the exponential of the smallest remaining exponent, and taking $t\to\infty$, then eliminating successively.
\section{Exact fiber and uniqueness}
Evaluation of \eqref{secular} at zero gives $F(0)=1/\xp$ by inertia normalization. Its logarithmic derivative gives $F'(0)/F(0)=-C$. Consequently
\begin{equation}\label{locks}
 P:=\prod_a\gamma_a=\xp\prod_i\lambda_i,\qquad
 Q:=\sum_a\frac1{\gamma_a}=C+\sum_i\frac1{\lambda_i}.
\end{equation}
Both invariants are needed; the second uses the calibrated intercept.

Conversely, choose any ordered rates satisfying strict interlacing and \eqref{locks}. Partial fractions in \eqref{secular} give the required residues and weights
\begin{equation}\label{weights}
 r_a=\frac{\prod_i(\lambda_i-\gamma_a)}
 {\prod_{b\ne a}(\gamma_b-\gamma_a)},\qquad
 x_a=\frac{\xp r_a}{\gamma_a}.
\end{equation}
Both products have sign $(-1)^{a-1}$; hence all weights are strictly positive. The rational ratio equals $1+\sum_a r_a/(s+\gamma_a)$ (same poles, residues, and value at infinity). Its value at zero gives exactly $\sum_a x_a=1-\xp$; its logarithmic derivative gives the prescribed $C$. The actual matrix built from \eqref{weights} has the prescribed eigenvalues. Moreover, the unique actual initial vector realizing the measured amplitudes is
\begin{equation}\label{initial}
 v(0)=\sum_i\lambda_i A_i e_i,
\end{equation}
by \eqref{visible}. This reconstructs every original component using the momentum identity, so it is not merely a formal fit of decay exponents. For rates near a strictly positive initial-lag baseline the reconstructed initial lags remain positive by continuity.

For $N=1$, the product in \eqref{locks} fixes the rate. For $N=2$, $P,Q$ fix the sum $PQ=\gamma_1+\gamma_2$ and product, hence the ordered roots. Equations \eqref{weights} and \eqref{initial} then fix every other unknown.

For $N\ge3$, write the monic polynomial
\[
 p(s)=\prod_a(s+\gamma_a)=s^N+e_1s^{N-1}+\cdots+e_{N-1}s+e_N.
\]
Here $e_j$ are elementary symmetric polynomials, distinct from the vectors $e_i$ above. The last two coefficients are fixed, $e_N=P$ and $e_{N-1}=PQ$. The other $N-2$ real coefficients are free locally: choose disjoint sign-changing intervals around the simple negative roots, strictly preserving interlacing and negativity. Small coefficient changes preserve the signs at all endpoints, so each interval still contains one real root, exhausting the degree. Simple roots depend smoothly on the coefficients; positive inertia and initial lags persist by the formulas above. All resulting states produce exactly \eqref{visiblecurve}. Conversely, every fully visible state in this record fiber satisfies \eqref{locks} and obeys the unique formulas \eqref{weights} and \eqref{initial}. Thus the dimension is exact locally, proving Theorem~\ref{main}. Any further open bounds with strict slack persist under sufficiently small variations.
\section{An explicit positive-lag alias}
Take $\xp=2/5$, $\lambda=(3/2,5/2,4)$ and $\gamma=(1,2,3)$. The weights from \eqref{weights} are $(9/20,1/10,1/20)$, giving $P=6$, $Q=11/6$, $C=31/60$. Consider instead the ordered roots of
\[
 q(z)=z^3-\frac{601}{100}z^2+11z-6.
\]
At $z=3/4,5/4,7/4,9/4,11/4,13/4$, respectively, its values are
\[
 -567/800,\quad 5/16,\quad163/800,\quad-57/200,
 \quad-323/800,\quad239/400 .
\]
Hence there is one root in each of $(3/4,5/4)$, $(7/4,9/4)$, $(11/4,13/4)$. They strictly interlace the measured exponents, differ from the baseline, and retain product $6$ and pairwise sum $11$. The resulting $Q=11/6$ is identical. In both worlds choose $D=-1$, $L_0=100$, $\varepsilon=1/100$, and $v(0)=\varepsilon\sum_i e_i$. Equation \eqref{visible} yields the exact common record
\[
 \Omega_p(t)=100-t-31/60-\varepsilon\sum_i\frac{e^{-\lambda_i t}}{\lambda_i}.
\]
All modes are visible. All rates are below $4$, and their distances from every $\lambda_i$ exceed $1/4$. Thus
\[
 \omega_a(t)=\gamma_a^{-1}+
 \varepsilon\sum_i\frac{e^{-\lambda_i t}}{\lambda_i-\gamma_a}
 >\frac14-12\varepsilon>0
\]
for every mathematical $t\ge0$. The ambiguity does not require vanishing or negative lags.
\section{Why a calibrated impulse differs}
Consider a unit normal-only initial perturbation, with all reservoir initial perturbations zero and no change in applied torque. The reservoir equations in Laplace variables give $\widehat{\delta\Omega}_a=\gamma_a\widehat{\delta\Omega}_p/(s+\gamma_a)$. The normal equation then yields
\[
 \widehat{\delta\Omega}_p(s)=\frac{1}{s\left[1+\xp^{-1}\sum_a x_a\gamma_a/(s+\gamma_a)\right]}
 =\frac{1}{sF(s)}.
\]
The complete impulse response determines the rational function $F$ and its nonzero poles and residues, hence the distinct rates and fractions. But unknown generic initial lags in \eqref{record} do not impose this numerator. The ambiguity is in the uncalibrated initial-state experiment, not a contradiction of calibrated transfer-function reconstruction or of the generic-lag modeling in \cite{montoli}.

The result is restricted to the exact, rigid, constant-rate, constant-torque model, known normalization and initial momentum, distinct rates and full modal visibility. It supplies neither a finite-noise stability law nor a conclusion about time-dependent coupling, invisible modes, actual neutron-star reservoir counts or Vela data. No experimental intervention is proposed.
\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.
\section*{Reproducibility}
The original research archive retained by the author contains the two research records, their original rational diagnostics and deterministic replay outputs. The finite checks verify the explicit example; the structural result is proved analytically above.

\end{document}